\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx,array,enumitem,xcolor,tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{ink}{HTML}{164568}
\definecolor{edge}{HTML}{993E23}
\definecolor{pale}{HTML}{E7F1F6}
\definecolor{light}{HTML}{F9ECE6}
\usepackage[colorlinks,allcolors=ink,bookmarksopen=false]{hyperref}
\hypersetup{pdftitle={Lossless Source Coding with Sublogarithmic Lookahead},pdfauthor={Ryan Saklad}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\X}{\mathcal X}
\newcommand{\Y}{\mathcal Y}
\newcommand{\M}{\mathcal M}
\newcommand{\E}{\mathbb E}
\newcommand{\gb}{\overline H}
\newcommand{\hc}{H_{\chi}}
\newcommand{\eps}{\varepsilon}
\newcommand{\bits}{\log_2}
\newcommand{\gec}{\mathcal H}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\gr}[1]{G^{\boxtimes #1}}
\newcommand{\pnd}[1]{p^{\otimes #1}}
\newcommand{\Lean}[1]{{\small\ttfamily #1}}

\setlist{itemsep=3pt,topsep=4pt,parsep=1pt}
\title{\vspace{-2.2em}Lossless Source Coding with\\Sublogarithmic Lookahead}
\author{Ryan Saklad}
\date{December 2026\vspace{-1em}}
\begin{document}
\maketitle
\begin{abstract}
\noindent
An encoder describes an entire source word in one fixed-length message.
The decoder must decide each letter after seeing at most $d$ future symbols of a correlated side sequence.
For finite memoryless pairs, let $R_d$ be the infimum reliable rate at fixed lookahead $d$.
We show that any fixed gap below $R_d$ bounds the chance of a completely correct answer by
$2\exp\{-c n\beta^{d+1}/(d+1)\}$, where $\beta$ is the smallest positive overlap of two channel rows.
One $c>0$ works for all lengths, delays and channels and all source laws with a given support size bound.
For every diverging sublogarithmic lookahead the exact rate is complementary graph entropy.
In particular, if every two supported letters can produce a common side symbol, any strict saving over source entropy requires at least logarithmic lookahead.
This answers a question of Weissman and El Gamal under a weaker support hypothesis.
The proof uses a graph entropy score and two exponential moments, one with the actual message and one with the message held fixed.
\end{abstract}

\section{Why a growing delay can be too short}\label{sec:model}

Choose a vertex of a triangle uniformly and show the decoder a uniformly chosen edge touching it.
The edge leaves two equally likely vertices.
Repeat the experiment independently $n$ times.
An encoder knows all the vertices and sends one message before the decoder begins.
If the decoder can first examine all the edges, one bit per vertex is the infimum reliable rate by Slepian and Wolf~\cite{slepian1973}.

Now require the decoder to name each vertex within $\lfloor\sqrt{\log n}\rfloor$ more edges.
The wait tends to infinity.
Yet the decoder needs $\bits 3$ bits per vertex, just as if it never saw an edge.
In fact, at any strictly lower rate the chance of a completely correct answer tends to zero.
The key fact about the triangle is that every \emph{pair} of vertices can produce a common edge.
No edge is possible from all three vertices.

\paragraph{Model.}
Let $(X_i,Y_i)$ be independent copies of $(X,Y)$ on finite alphabets
$\X,\Y$, with $X\sim p$ and $Y\mid X=x\sim K(\cdot\mid x)$.
Take $\X$ to be the support of $p$.
Write $X^n=(X_1,\ldots,X_n)$ and similarly for $Y^n$.
For each $n$ a code consists of functions
\begin{equation}\label{eq:model}
 M=f_n(X^n)\in\M_n,\qquad
 \widehat X_i=g_{n,i}\bigl(M,Y^{\min\{i+d_n,n\}}\bigr),\qquad 1\le i\le n.
\end{equation}
The nonnegative integer $d_n$ is the lookahead.
Every decision is final, and the encoder has no access to $Y^n$.
The quantities of interest are
\[
 r_n=n^{-1}\log|\M_n|,\qquad
 \sigma_n=\Pr(\widehat X^n=X^n).
\]
Logs and entropies use natural units unless specified in bits.
For a schedule $\mathbf d=(d_n)_{n\ge1}$ let $R(\mathbf d)$ be the infimum of the real numbers $R$ for which some codes have $r_n\le R$ eventually and $\sigma_n\to1$.
Write $R_d$ for the constant schedule of lookahead $d$.
Infima allow a vanishing rate overhead, including the rounding of message lengths.

\paragraph{A bound that holds at every length.}
Define the overlap and its positive minimum by
\[
 \omega(x,x')=\sum_y\min\{K(y\mid x),K(y\mid x')\},
 \qquad
 \beta=\min_{\omega(x,x')>0}\omega(x,x').
\]
We include equal letters, so $0<\beta\le1$ even for a channel with disjoint rows.
The minimum positive overlap measures the difficulty of distinguishing the easiest pair among those that can be confused.

\begin{theorem}[Uniform strong converse]\label{thm:uniform}
For every positive integer $N$ and every $\Delta>0$, there is a constant $c=c(N,\Delta)>0$ with the following property.
Take any source law with $|\X|\le N$, any finite side channel, any $n\ge1$ and any lookahead $d\ge0$.
Every code in~\eqref{eq:model} at this length satisfies
\begin{equation}\label{eq:uniform}
 r_n\le R_d-\Delta
 \quad\Longrightarrow\quad
 \sigma_n\le 2\exp\left(-c\,\frac{n\,\beta^{d+1}}{d+1}\right).
\end{equation}
\end{theorem}

Here $R_d$ concerns arbitrarily long words with the \emph{same} wait $d$.
One can compare a code with a different $R_d$ at each length.
The bound is exponential in $n$ for fixed channel and bounded delay.
Even if the source and channel vary with $n$, the bound goes to zero whenever the rate gap persists, the support sizes remain bounded and $n\beta_n^{d_n+1}/(d_n+1)\to\infty$.

\paragraph{A single rate for short waits.}
For the rest of the introduction fix the source and channel.
Join different letters $x,x'$ in $G$ if $K(y\mid x)K(y\mid x')>0$ for some $y$.
In the strong power $\gr{k}$, two different words are adjacent if each coordinate pair is equal or adjacent in $G$.
Thus adjacency means that the words can give exactly the same side word.
A proper coloring $c$ assigns distinct colors to adjacent words.
Set
\begin{equation}\label{eq:rate}
 h_k=\hc(\gr{k},\pnd{k})=\min_c H(c(X^k)),\qquad
 \gb(G,p)=\inf_{k\ge1}\frac{h_k}{k}.
\end{equation}
There are finitely many partitions into color classes, so the minimum exists.
Pairing the colors of consecutive blocks gives $h_{j+k}\le h_j+h_k$.
Consequently $h_k/k$ tends to its infimum.
This is the chromatic-entropy description of \emph{complementary graph entropy}~\cite{marton1993,alon1996,koulgi2003}.

\begin{theorem}[Lossless coding with sublogarithmic lookahead]\label{thm:rate}
For every fixed delay $d$, one has $R_d\ge\gb(G,p)$.
Let $d_n=o(\log n)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\limsup_n r_n<\gb(G,p)$, then $\sigma_n\to0$.
In fact, $\sigma_n\le\exp(-n^{1-\eps})$ eventually for every $\eps>0$.
\item If $d_n\to\infty$, then $R(\mathbf d)=\gb(G,p)$.
\end{enumerate}
\end{theorem}

In particular, the rate in part~(b) depends on the channel only through which pairs of its rows overlap.
A color and a side word determine the source word, so
\[
 kH(X\mid Y)=H(c(X^k)\mid Y^k)\le H(c(X^k)).
\]
Using the identity coloring for the other bound gives
$H(X\mid Y)\le\gb(G,p)\le H(X)$.
Either inequality can be strict, and both are strict in the pentagon example in Section~\ref{sec:pentagon}.

\begin{corollary}[A criterion for a strict saving]\label{cor:criterion}
For any $d_n=o(\log n)$, one has $R(\mathbf d)<H(X)$ exactly when $G$ is incomplete.
A single nonedge permits a strict saving at $d=0$.
If $G$ is complete, whole-word success tends to zero at every rate strictly below $H(X)$.
\end{corollary}

\begin{proof}
For complete $G$, every strong power is complete, so a proper coloring retains the whole word and $h_k=kH(X)$.
Theorem~\ref{thm:rate}(a) gives the converse.
One can always code $X^n$ alone at any rate above $H(X)$.
If $a,b$ are nonadjacent, merge them into one color and leave every other letter its own color.
The entropy decreases by
\[
 (p(a)+p(b))\,h\left(\frac{p(a)}{p(a)+p(b)}\right)>0,
 \qquad h(t)=-t\log t-(1-t)\log(1-t).
\]
Compress the entire color word in advance.
After a correct color decoding, the current side symbol resolves the merged color because the two rows have disjoint supports.
This is the one-letter case of the construction in Section~\ref{sec:colors}.
\end{proof}

\paragraph{How long must the wait be?}
Suppose $\limsup_n r_n<\gb(G,p)$ and $\liminf_n\sigma_n>0$.
By Theorems~\ref{thm:uniform} and~\ref{thm:rate}, the quantity $n\beta^{d_n+1}/(d_n+1)$ is bounded.
When $\beta<1$, taking logarithms gives
\begin{equation}\label{eq:logscale}
 d_n\ \ge\ \frac{\log n-\log\log n}{\log(1/\beta)}-O(1).
\end{equation}
Indeed this follows immediately when $d_n+1\ge \log n/\log(1/\beta)$.
Otherwise $\log(d_n+1)\le\log\log n+O(1)$.
No monotonicity of the waits is needed.

At $\beta=1$ the hypotheses above cannot hold. Rows are identical
or have disjoint supports. Write $A$ for the row class, which $Y$
reveals. Thus $H(X\mid Y)=H(X\mid A)$. To color each clique with
fixed $A^k$, group its words by $j=\lfloor-\log p(X^k\mid A^k)\rfloor$
and report $j$ and the rank within that group. A group has size at
most $e^{j+1}$, so given $j$ the rank has entropy at most $j+1$ and its
mean is at most $kH(X\mid A)+1$; moreover $j$ takes $O(k)$ values. Hence
$h_k\le kH(X\mid Y)+O(\log(k+1))$, proving $\gb(G,p)=H(X\mid Y)$.
Below this entropy even a decoder with all of $Y^n$ has vanishing
success. For each side word it can recover at most one source word
per message, while with probability tending to one the conditional
word probability is at most $e^{-n(H(X\mid Y)-\eps)}$ for any
$\eps>0$ by the law of large numbers.

Weissman and El Gamal~\cite[Theorem~7]{weissman2006} showed that every fixed $R>H(X\mid Y)$ is achievable with $d_n=\lceil C(R)\log n\rceil$ for large enough $C(R)$.
In the remarks following that theorem they asked whether logarithmic growth is necessary for rates in $(H(X\mid Y),H(X))$ under positivity.
The bound above answers this affirmatively under the weaker condition of pairwise overlap.

\paragraph{Proof idea.}
Consider a block of $k>d$ consecutive letters.
Fix the message and all side symbols before the block.
Each candidate source block now has a well-defined probability of passing the decisions due within the block.
The first position at which two candidates disagree determines how easily both can pass.
The candidates likely enough to pass form an independent set in a graph that records the deadlines.

The encoder can still choose its message after inspecting the entire word.
We deal with that freedom by summing a score over blocks.
With the whole source held fixed, simultaneous success and a large loss of score are unlikely.
With just the message held fixed, the graph structure makes a high score unlikely.
The second estimate applies to each possible message and costs exactly one factor of $|\M_n|$ when we restore the encoder.

\section{Graphs for decisions with deadlines}\label{sec:related}

The lossless model~\eqref{eq:model} is that of Weissman and El Gamal~\cite[Section~V]{weissman2006}.
To see the role of the deadlines it helps to distinguish two classical graph entropies.

\paragraph{Coloring a whole word.}
In zero-error coding, Witsenhausen~\cite{witsenhausen1976} related the worst-case message count to the chromatic number of a strong power; see K\"orner and Orlitsky~\cite{korner1998} for a survey of zero-error information theory and graph entropies.
Color entropy weights these classes by their probabilities.
Koulgi, Tuncel, Regunathan and Rose~\cite[Theorem~1]{koulgi2003} identify complementary graph entropy~\eqref{eq:rate} as the asymptotic rate for zero-error coding with decoder side information.
Their encoder can use variable-length messages.
Here message length is fixed, block error is allowed and the decoder has successive deadlines.
This last requirement also differs from allowing a vanishing expected fraction of errors, treated separately in~\cite[Section~IV]{weissman2006}.

\paragraph{Choosing an independent set.}
For a graph $F$ on a finite set $\mathcal V$ and a strictly positive law $\mu$ on that set, write
\begin{equation}\label{eq:entropy}
 \gec(F,\mu)=\min_{a\in\mathcal A(F)}
       \sum_v\mu(v)\log\frac1{a(v)},\qquad
 \mathcal A(F)=\operatorname{conv}\{\mathbf 1_I:I\text{ independent in }F\}.
\end{equation}
This is K\"orner's graph entropy~\cite{korner1973}, in the vertex packing form of Csisz\'ar et al.~\cite[Lemma~8]{csiszar1990}.
See also K\"orner and Longo~\cite{kornerlongo1973}.
A point $a$ specifies the inclusion probabilities of a random independent set.
A uniform mixture of singletons is positive everywhere.
The objective tends to infinity at a zero coordinate, so a positive minimum point exists by compactness.

Equivalently one may minimize $I(V;W)$ over auxiliaries $W$ with $V\sim\mu$ and with the support of $V\mid W=w$ independent for each $w$ of positive probability.
Indeed, choose a random independent set with inclusion probabilities $a$.
Given $V=v$, draw $W$ from its law conditioned on containing $v$.
Relative to the original independent-set law, the conditional divergence is $-\log a(v)$.
Averaging bounds the mutual information above, since replacing the marginal of $W$ by another law only increases average conditional divergence.
Conversely, given an auxiliary, draw $w$ under its marginal and take its conditional support as the random set.
For each $v$, the marginal probability of the labels compatible with it is $a(v)$.
The divergence of $W\mid V=v$ from the marginal is at least $-\log a(v)$, by conditioning that marginal on these labels.
This proves the equivalence.

At zero lookahead the rate is $\gec(G,p)$ by Weissman and El Gamal~\cite[Theorem~2]{weissman2006}.
It is also the limiting color-entropy rate of the OR powers of $G$, where one adjacent coordinate suffices for an edge~\cite[Theorem~5]{alon1996}.
The difference from the strong powers in~\eqref{eq:rate} matters even on five letters.

\paragraph{The deadline graph.}
Fix $k>d$ and let $\ell=k-d$.
Only the first $\ell$ letters have deadlines within a length-$k$ block, as in Figure~\ref{fig:block}.
The graph $D_{k,d}$ joins two words $v,w\in\X^k$ if, for some $i\le\ell$,
\begin{equation}\label{eq:deadline}
 v_i\ne w_i\qquad\text{and}\qquad
 \omega(v_j,w_j)>0\quad\text{for all }1\le j\le i+d.
\end{equation}
It suffices to check the first disagreement, since its deadline comes no later than any other disputed deadline.
On a set of possible source blocks, exact decoding of all $\ell$ letters at their own deadlines is possible precisely when the set is independent.
An edge forces the same observed prefix to require two different answers.
In the absence of an edge, all candidates consistent with an observed prefix have the same current letter.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.72cm,y=.68cm,>=Latex,font=\small]
\node[anchor=east] at (-.18,1.25) {source};
\node[anchor=east] at (-.18,0) {side};
\foreach \y/\lab in {1.25/{\mathbf X_{<b}},0/{\mathbf Y_{<b}}}{
  \draw[draw=black!40,fill=black!4] (0,\y-.45) rectangle (3,\y+.45);
  \node at (1.5,\y) {$\lab$};
  \node at (11.7,\y) {$\cdots$};
}
\foreach \i in {3,...,8} {
  \draw[draw=ink,fill=pale] (\i,.8) rectangle (\i+1,1.7);
}
\foreach \i in {9,10} {
  \draw[draw=edge,fill=light] (\i,.8) rectangle (\i+1,1.7);
}
\foreach \i in {3,...,10} {
  \draw[draw=ink] (\i,-.45) rectangle (\i+1,.45);
}
\draw[decorate,decoration={brace,amplitude=4pt},ink] (3,1.86)--(9,1.86) node[midway,above=5pt] {$k-d\text{ tested letters}$};
\draw[decorate,decoration={brace,amplitude=4pt},edge] (9,1.86)--(11,1.86) node[midway,above=5pt] {$d\text{ late letters}$};
\draw[decorate,decoration={brace,mirror,amplitude=4pt},ink] (3,-.60)--(11,-.60) node[midway,below=5pt] {$\mathbf Y_b$};
\fill[ink] (8.5,1.25) circle (2pt);
\draw[->,thick,ink] (8.5,1.25)--(10.5,.02);
\fill[ink] (3.5,1.25) circle (2pt);
\draw[->,thick,ink] (3.5,1.25)--(5.5,.02);
\end{tikzpicture}
\caption{A block with $k=8$ and $d=2$. Arrows mark the first and last tested deadlines. The tests omit the two late source letters, but their side symbols can still matter. The decoder sees all earlier side blocks and the entire message.}
\label{fig:block}
\end{figure}

Put $H_{k,d}=\gec(D_{k,d},\pnd{k})$.
The auxiliary in Weissman and El Gamal~\cite[Theorem~6]{weissman2006} is a label $W$ generated from $X^k$ with $H(X_i\mid W,Y^{i+d})=0$ for $i\le\ell$.
By the preceding observations their block quantity is $H_{k,d}/k$.
Their estimates give $H_{k,d}\le kR_d\le H_{k,d}+dR_0$.
For completeness we prove the two comparisons needed here with a simple literal code for late letters.

\begin{proposition}[Block comparisons]\label{prop:block}
For $k>d$,
\begin{equation}\label{eq:block}
 kR_d\le H_{k,d}+d\log|\X|,
 \qquad H_{k,d}\ge(k-d)\gb(G,p).
\end{equation}
\end{proposition}

\begin{proof}
We recall an independent-set covering argument~\cite{korner1973,csiszar1990,csiszar2011}.
Take a graph $F$ and law $\mu$ as in~\eqref{eq:entropy}.
Write $h=\gec(F,\mu)$ and take an optimal $a$.
For $\eta>0$ draw $\lceil\exp(m(h+2\eta))\rceil$ lists independently.
Each list consists of $m$ independent sets drawn independently from the mixture for $a$.

A word $(v_1,\ldots,v_m)$ is covered by one list if $v_j$ lies in the $j$th set for all $j$.
The probability of this event is $\prod_j a(v_j)$.
For i.i.d.\ words under $\mu$, this product is at least $\exp(-m(h+\eta))$ with probability tending to one, by the law of large numbers applied to $-\log a(V)$.
A word satisfying this inequality is missed by all lists with probability at most $\exp(-\exp(m\eta))$.
By averaging, deterministic lists cover all but a mass tending to zero.

Apply this construction to $D_{k,d}$ and the $m=\lfloor n/k\rfloor$ complete blocks.
Send the index of a covering list, reserving one index for a miss.
Also send the final $d$ letters of each block and the incomplete suffix literally.
If there is a covering list, its independent sets let the decoder reconstruct each tested letter at its deadline.
As $n\to\infty$, then $\eta\downarrow0$, this proves the first bound.

For the second, fix the last $d$ letters to any value $s$ and restrict an independent set of $D_{k,d}$ to words ending in $s$.
The remaining prefixes are independent in $\gr{\ell}$.
Indeed a common possible side prefix of length $\ell$ could be extended across their identical suffix and would give a deadline conflict.
Applying this restriction to a random independent set and averaging the cost first over the source prefixes, then the suffixes, gives
\[
 H_{k,d}\ge\gec(\gr{\ell},\pnd{\ell}).
\]
To finish, apply the list construction with $F=\gr{\ell}$ and $\mu=\pnd{\ell}$.
Each list covers an independent set in $\gr{m\ell}$, since two distinct covered words differ in a block where they are nonadjacent.
Color covered words by the first covering list and give each missed word its own color.
With missed mass $\eps_m\to0$, the entropy of this coloring is at most
\[
 \log 2 + \log \lceil \exp(m(\gec(F,\mu)+2\eta))\rceil
       +\eps_m m\ell\log|\X|.
\]
Divide by $m$ and take the two limits to get $\ell\gb(G,p)\le\gec(F,\mu)$.
\end{proof}

\paragraph{Which information is available.}
In coding with local access, Vatedka, Chandar and Tchamkerten~\cite[Theorem~2 and Section~V]{vatedka} use the same pairwise overlap condition and the same merge of two disjoint rows.
They restrict the number of compressed bits read for a query while allowing access to the entire side word.
Yuan et al.~\cite[Section~VI, Theorem~6]{yuan2024} characterize constant locality for approximate computation with decoder side information when one side symbol can accompany every source letter.
Equation~\eqref{eq:model} permits the decoder to read every message bit immediately.
Only the side word arrives over time.
In a streaming code even the number of message bits transmitted so far can be constrained~\cite{chang2007}.
A converse that relies on this latter constraint need not apply here.
In other delay models the encoder also knows the side sequence when its arrival at the decoder may be delayed~\cite{simeone2013}, or separate encoders sample correlated sources with unknown relative offsets~\cite{matsuta2020}.

\paragraph{Earlier strong converses.}
The causal-decoder theorem stated by Zhou and Hero~\cite[Theorems~1 and~3]{zhou2019} would imply exponential decay for bounded waits at a strict gap below $\gb(G,p)$.
To see the comparison, suppose $d_n\le d_0$ and group $k>d_0$ letters into a supersymbol $(Z,V)$, with $V$ the last $d_0$ letters.
Given the full current side supersymbol the causal decoder can simulate all decisions on $Z$.
One can fix the final incomplete source block to a value for which the success on these tests is at least its average.
The complete blocks retain their i.i.d.\ law.

Use zero distortion for the test of reproducing $Z$ exactly.
For the auxiliary $W$ in the one-decoder rate formula, the support of $Z$ given $W=w,V=v$ is independent in $\gr{k-d_0}$ by the common-suffix argument.
Hence $I(Z,V;W)\ge I(Z;W\mid V)\ge(k-d_0)\gb(G,p)$.
Taking $k$ large and fixed absorbs the gap.
This comparison gives the decoder the entire current side block, so it does not yield the sharper threshold $R_d$ or the dependence on the block size as $d$ grows.
Our proof is independent of that theorem and its exponent estimates.

\section{Two exponential moments}\label{sec:finite}

We first prove a finite converse for an arbitrary test block length.
The input is a function $s(v)$ on source blocks.
We want a high mean and a bound on its exponential over every independent set.
These two requirements point to the minimizer in~\eqref{eq:entropy}.

\begin{lemma}[A bounded graph score]\label{lem:score}
For $F,\mu$ as in~\eqref{eq:entropy} with $m$ vertices, there is a function $s$ such that
\begin{equation}\label{eq:score}
 0\le s(v)\le\log m,\qquad
 \sum_{v\in I}\mu(v)e^{s(v)}\le1
 \quad(I\text{ independent}),
 \qquad
 \E_\mu s\ge\gec(F,\mu)-1.
\end{equation}
Without the bound $\log m$, one can attain mean $\gec(F,\mu)$.
\end{lemma}

\begin{proof}
Let $a$ minimize~\eqref{eq:entropy} and $s_0(v)=-\log a(v)$.
The supporting hyperplane at the minimizer gives the certificate of Csisz\'ar et al.~\cite[proof of Theorem~1]{csiszar1990}.
Indeed, differentiate the objective at zero along the line $(1-t)a+t\mathbf 1_I$.
The right derivative $1-\sum_{v\in I}\mu(v)/a(v)$ is nonnegative.
This proves the exponential budget for $s_0$.
Each $a(v)\le1$, so $s_0\ge0$.

Set $s(v)=\min\{s_0(v),\log m\}$.
The budget is preserved.
Using it on each singleton and writing $u_+=\max\{u,0\}$, we have
\[
 \mu(v)(s_0(v)-\log m)_+
 \le \mu(v)e^{s_0(v)-\log m}\le 1/m.
\]
Thus the mean loss is at most one nat, regardless of the smallest source probability.
\end{proof}

The exponential budget plays a role similar to the one in the finite-length converse of Kostina and Verd\'u~\cite[Property~2 and Theorem~7]{kostina2012}.
There a fixed reproduction word determines the test.
Here a message and past side observations determine the independent set tested next.
The direct graph argument applies at zero distortion.

\begin{proposition}[Finite converse]\label{prop:finite}
Fix a length-$n$ code, lookahead $d$, and an integer $k>d$.
Put $B=\lfloor n/k\rfloor$.
Suppose a score $s:\X^k\to[0,C]$ has mean $h$ under $\pnd{k}$ and satisfies the independent-set budget in~\eqref{eq:score} for $D_{k,d}$.
For any $\alpha>0$ with $\alpha C\le\beta^{d+1}/2$,
\begin{equation}\label{eq:finite}
 \sigma_n\le
 \exp\left\{\frac{\alpha}{1+\alpha}
 \left[\log|\M_n|+B\log2-B\left(h-\frac{\alpha C^2}{2}\right)\right]\right\}.
\end{equation}
\end{proposition}

\begin{proof}
Write $\mathbf X_b,\mathbf Y_b$ for the source and side words in the $b$th full block.
Simulate just the decisions on its first $k-d$ letters, at their original deadlines.
Let $A_b$ be the event that all these decisions are correct and $A=\bigcap_b A_b$.
Then $\sigma_n\le\Pr(A)$.
The encoder still sees the entire length-$n$ word, including its incomplete suffix.

\paragraph{Which words can pass?}
Fix the block index $b$, a message $m$, and the history $u=\mathbf Y_{<b}$ of earlier side blocks.
For a putative current source block $v$, write $\lambda(v)$ for the probability of failing the tests in this block when the current side word is sampled from $K^{\otimes k}(\cdot\mid v)$.
The decoder uses the fixed $m,u$.
This experiment is defined even if $m$ is never sent on a word with this block.

Suppose $v,w$ are adjacent in $D_{k,d}$ and first differ at $i$.
At a side prefix through $i+d$ producible by both, at least one of the two decisions at $i$ is wrong.
The overlap of the two prefix laws therefore gives
\[
 \lambda(v)+\lambda(w)\ge
 \sum_{y^{i+d}}\min\left\{\prod_{j=1}^{i+d}K(y_j\mid v_j),
                           \prod_{j=1}^{i+d}K(y_j\mid w_j)\right\}
 \ge \prod_{j=1}^{i+d}\omega(v_j,w_j)
 \ge\beta^{d+1}.
\]
The middle bound uses the product of the coordinatewise minima.
In the last bound every factor before $i$ equals one.
This cancellation is why the exponent of $\beta$ counts the window length $d+1$, even when $k$ is much larger.

Put $\rho=\beta^{d+1}/2$.
The set $I_b(m,u)=\{v:\lambda(v)<\rho\}$ is independent.
Retain the score only for these candidates by setting
\[
 q_b(m,u,v)=s(v)\mathbf 1_{\{v\in I_b(m,u)\}},\qquad
 Q(m)=\sum_{b=1}^B q_b(m,\mathbf Y_{<b},\mathbf X_b).
\]

\paragraph{The actual message.}
Condition on the entire source word.
This fixes $M$, and the side blocks are independent with their original channel rows.
Given the earlier side blocks $u$, let $v=\mathbf X_b$.
Then
\[
 \E\left[\mathbf 1_{A_b}\exp\{-\alpha q_b(M,u,v)\}
           \,\middle|\, X^n,\mathbf Y_{<b}=u\right]
 \le e^{-\alpha s(v)}.
\]
For $v\in I_b(M,u)$ the two scores agree.
Otherwise the retained score is zero and passing has probability at most
$1-\rho\le e^{-\rho}\le e^{-\alpha s(v)}$.
Iterate from the last block to the first and then average over the i.i.d.\ source blocks.
This gives
\begin{equation}\label{eq:negative}
 \E\big[\mathbf 1_A e^{-\alpha Q(M)}\big]\le
       \big(\E e^{-\alpha s(X^k)}\big)^B.
\end{equation}

\paragraph{A fixed message.}
Now choose $m$ in advance, leaving the source and side words under their original joint law.
Conditional on the earlier pairs of blocks, the next source block still has law $\pnd{k}$.
With $I=I_b(m,u)$, the conditional mean of $\exp\{q_b(m,u,\mathbf X_b)\}$ is
\[
 \sum_{v\in I}\pnd{k}(v)e^{s(v)}+\pnd{k}(I^c)\le2.
\]
Iterating gives $\E e^{Q(m)}\le 2^B$.
Since the exponential is nonnegative, summing over possible messages bounds the moment for the actual encoder.
\begin{equation}\label{eq:positive}
 \E e^{Q(M)}\le\sum_{m\in\M_n}\E e^{Q(m)}\le|\M_n|2^B.
\end{equation}
In particular this step has never conditioned the source on the chosen message.

\paragraph{Combining the bounds.}
H\"older's inequality applied to
$(\mathbf 1_A e^{-\alpha Q(M)})^{1/(1+\alpha)}(e^{Q(M)})^{\alpha/(1+\alpha)}$
gives, by~\eqref{eq:negative} and~\eqref{eq:positive},
\begin{equation}\label{eq:moment}
 \Pr(A)\le
 \big(\E e^{-\alpha s(X^k)}\big)^{B/(1+\alpha)}
          (|\M_n|2^B)^{\alpha/(1+\alpha)}.
\end{equation}
For $z\ge0$, Taylor's theorem gives $e^{-z}\le1-z+z^2/2$.
Hence $\E e^{-\alpha s(X^k)}\le 1-\alpha h+\alpha^2 C^2/2\le
\exp(-\alpha h+\alpha^2 C^2/2)$.
Substitution proves~\eqref{eq:finite}.
\end{proof}

\section{Uniformity in the source and channel}\label{sec:uniform}

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
Put $\delta=\Delta/4$, $L=1+\log(N+1)$ and choose a positive integer $J$ with $J\delta\ge L+\log2$.
Choose
\[
 D=\min\left\{1,\frac{\log2}{2L},\frac{\delta}{L^2}\right\},
 \qquad c=\frac{D\delta}{J}.
\]
For the current delay let
\[
 k=J(d+1),\quad B=\lfloor n/k\rfloor,\quad
 b=\beta^{d+1},\quad \alpha=Db/k.
\]
Use the score of Lemma~\ref{lem:score} on $D_{k,d}$.
Its upper bound is at most $kL$ and its mean $h$ satisfies
\[
 kR_d\le H_{k,d}+d\log|\X|\le h+(d+1)L
\]
by Proposition~\ref{prop:block}.
Also $\alpha kL\le b/2$, so we may take $C=kL$ in Proposition~\ref{prop:finite}.

The two costs per block obey
\[
 (d+1)L+\log 2\le k\delta,\qquad
 \alpha(kL)^2/2\le k\delta.
\]
As $h\le kL$, we have $R_d\le2L$.
Using the gap and $0\le n-Bk<k$, the bracket in~\eqref{eq:finite} is therefore at most
\[
 (n-Bk)R_d-4n\delta+2Bk\delta\le2kL-2n\delta.
\]
Since $0<\alpha\le1$, multiplying by $\alpha/(1+\alpha)$ gives an upper bound of
\[
 2\alpha kL-\alpha n\delta
 \le\log2-c\,\frac{n\beta^{d+1}}{d+1}.
\]
Exponentiating yields~\eqref{eq:uniform}.
\end{proof}

The choice $k=J(d+1)$ leaves room for the late letters while keeping the number of blocks proportional to $n/(d+1)$ up to rounding.
Only $N$ and the rate gap enter $J$ and $D$.
The clipping in Lemma~\ref{lem:score} is essential to this particular choice of constants.
The untruncated optimizer could have range as large as $k\log(1/\min_x p(x))$.

\section{Coloring blocks and identifying the rate}\label{sec:colors}

\begin{proposition}[Coding a fixed coloring]\label{prop:color}
For any $k\ge1$ and proper coloring $c$ of $\gr{k}$, every rate above
$H(c(X^k))/k$ is achievable with lookahead $k-1$.
\end{proposition}

\begin{proof}
Use $c$ on each of the $m=\lfloor n/k\rfloor$ complete blocks.
The colors are independent with a common law $\nu$.
For any $\delta>0$ the set of color strings of mass at least
$\exp(-m(H(\nu)+\delta))$ has at most $\exp(m(H(\nu)+\delta))$ elements and probability tending to one.
The latter follows by applying the law of large numbers to the color surprisal.
Send the index of the color string in this set, with one overflow index, and the last $n-mk$ source letters literally.
The limiting upper rate is at most $(H(\nu)+\delta)/k$.

The decoder reads all colors from the message before making its first decision.
At the first deadline of a block it can already read the \emph{whole} side block.
At most one source block of the indicated color can have produced it.
Otherwise two adjacent words would share a color.
Thus decoding is exact unless the color string overflows.
Choose $\delta$ within the rate slack.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rate}]
First fix $d$ and consider codes achieving a rate $R$ at this delay.
Fix $k>d$ and take the untruncated score $s_0$ of Lemma~\ref{lem:score} on $D_{k,d}$.
Write $C=\max s_0$, which is finite.
For every sufficiently small fixed $\alpha>0$, Proposition~\ref{prop:finite} applies.
Divide the logarithm of~\eqref{eq:finite} by $\frac{\alpha}{1+\alpha}B$, where $B=\lfloor n/k\rfloor$, and let $n\to\infty$.
Since $\sigma_n\to1$ and $n/B\to k$, this gives
\[
 0\le kR+\log 2-H_{k,d}+\alpha C^2/2.
\]
Let $\alpha\downarrow0$ and use Proposition~\ref{prop:block} to get
$kR\ge(k-d)\gb(G,p)-\log 2$.
Now let $k\to\infty$ and take the infimum over achievable rates.
This proves $R_d\ge\gb(G,p)$.

For part~(a), a fixed positive gap below $\gb(G,p)$ now gives the same gap below $R_{d_n}$.
At $d_n=o(\log n)$ we have
\[
 \log\left(\frac{cn\beta^{d_n+1}}{d_n+1}\right)
 =\log n+(d_n+1)\log\beta-\log(d_n+1)+\log c
 =\log n-o(\log n)
\]
for the fixed positive $c$ in Theorem~\ref{thm:uniform}.
Thus the magnitude of the exponent in~\eqref{eq:uniform} eventually exceeds $n^{1-\eps}+\log 2$ for every $\eps>0$, as claimed.

For part~(b), take any $R>\gb(G,p)$.
Some fixed $k$ admits a coloring with entropy strictly below $kR$ by~\eqref{eq:rate}.
Eventually the decoder has at least $k-1$ symbols of lookahead, so Proposition~\ref{prop:color} applies.
This gives the upper bound, and part~(a) gives the lower bound.
\end{proof}

The same construction shows that $\lim_{d\to\infty}R_d=\gb(G,p)$.
One can also allow arbitrary fluctuations in the wait whenever it returns infinitely often to some finite value.

\begin{corollary}[Recurring waits]\label{cor:recurrent}
If $d_n$ does not tend to infinity, let $d_*$ be the least value it takes infinitely often.
Then $R(\mathbf d)=R_{d_*}$, with no growth condition on the other waits.
\end{corollary}

\begin{proof}
Infinitely many terms lie in a finite initial interval of integers, so $d_*$ exists.
Eventually $d_n\ge d_*$, and the decoder can ignore extra observations.
Conversely, at any rate strictly below $R_{d_*}$, Theorem~\ref{thm:uniform} forces success to tend to zero exponentially along the lengths with $d_n=d_*$.
Such a rate cannot be reliable.
\end{proof}

\section{When one future observation helps}\label{sec:pentagon}

Replace the triangle by a pentagon.
Take $X$ uniform on $\mathbb Z/5\mathbb Z$ and let $Y$ be the label of a uniformly chosen incident edge, where label $y$ means $\{y,y+1\}$.
As before $H(X\mid Y)=\log 2$.
The graph is now the five-cycle $C_5$.
Its two graph entropies are classical~\cite[Example~1]{koulgi2003}, based on Shannon's two-letter construction~\cite{shannon1956} and Lov\'asz's capacity bound~\cite{lovasz1979}.
The following direct comparison identifies a difference that can already be seen between deadlines zero and one.

\begin{proposition}[Two waits on the five-cycle]\label{prop:pentagon}
At zero lookahead every length-$n$ code satisfies
\[
 1-|\M_n|(2/5)^n\le4(1-\sigma_n).
\]
Thus $R_0\ge\log(5/2)$.
At lookahead one every rate above $\tfrac12\log 5$ is achievable, and $\tfrac12\log 5<\log(5/2)$.
\end{proposition}

\begin{proof}
Call a source word good if its conditional probability of any error is less than $1/4$.
Keep its message and its source prefix through position $i-1$ fixed.
Among good words compatible with these values, the possible next vertices are independent in $C_5$.
Indeed if two were adjacent, their side prefixes through $i$ would have overlap at least $1/2$.
They have identical past rows, and their current rows give probability $1/2$ to the shared edge.
The decoder must choose the same answer on a common prefix, so the sum of the two conditional error probabilities would be at least $1/2$.
An independent set has at most two vertices.
Consequently at most $2^n$ good words can share a message, by counting the branches of the source prefix tree.
The total mass of good words is at most $|\M_n|(2/5)^n$, and its complement has mass at most $4(1-\sigma_n)$.

For lookahead one, group successive letters in pairs and send
$c(x_1,x_2)=x_1+2x_2\bmod 5$.
For two pairs capable of producing the same side pair their coordinate differences are represented by $a,b\in\{-1,0,1\}$.
Equality of the colors implies $a+2b=0\bmod 5$.
Since $|a+2b|\le3$, this forces $a=b=0$.
Thus every pair is identified at its first deadline.
An odd final letter can be sent literally.
The resulting message has size $5^{\lceil n/2\rceil}$, as required.
\end{proof}

For completeness, the two inequalities on the rates are equalities.
The zero-lookahead formula in~\cite[Theorem~2]{weissman2006} permits an auxiliary that, given $X$, selects uniformly one of the two independent pairs containing it.
Its mutual information with $X$ is $\log5-\log2$.
By Lov\'asz's bound~\cite{lovasz1979}, every independent set in $C_5^{\boxtimes k}$ has size at most $5^{k/2}$.
Every color thus has probability at most $5^{-k/2}$, giving $h_k\ge (k/2)\log 5$.
Theorem~\ref{thm:rate} gives the matching converse at lookahead one.
The two examples therefore have the following rates, all in bits per letter.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
& $d=0$ & $d=1$ & $d_n\to\infty$, $d_n=o(\log n)$ & All side symbols \\
\midrule
Triangle & $\bits 3$ & $\bits 3$ & $\bits 3$ & $1$\\
Pentagon & $\bits(5/2)$ & $\tfrac12\bits 5$ & $\tfrac12\bits 5$ & $1$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Two independent sources.}\label{par:joint}
Theorem~\ref{thm:rate}(b) also transfers a strict inequality from the theory of complementary graph entropy to coding with deadlines.
For the subadditivity question see Tuncel et al.~\cite{tuncel2009}.
Building on Haemers~\cite{haemers1979}, Charpenay, Le Treust and Roumy~\cite[Theorem~16, equation~(80)]{charpenay2026} show that for the Schl\"afli graph and its complement, both with uniform vertex laws, complementary graph entropy on the strong product is strictly less than the sum for the two factors.
For each graph, let a vertex emit a uniformly chosen incident edge (both graphs are regular of positive degree).
Run these experiments independently.
Two pairs of vertices can yield the same pair of edges precisely when their corresponding vertices in each graph are equal or adjacent.
The graph for the joint experiment is therefore the strong product.
For \emph{every} diverging sublogarithmic wait, jointly encoding the two sources can thus strictly improve on the sum of their individual optimum rates.

\section{Scope and formal statements}\label{sec:formal}

The conclusions concern finite memoryless pairs, fixed-length messages and exact whole-word recovery.
They give infima and converses at strict rate gaps.
They impose no computational limits and make no assertion about success at the boundary rate.
Equation~\eqref{eq:logscale} is a necessary condition.
The optimal coefficient of $\log n$ can depend on the probabilities within the channel rows, not only on the confusability graph.

The table lists the principal Lean~4 declarations.
Finite success bounds use natural logarithms.
The formal operational rates use bits, so the formal statement of Theorem~\ref{thm:uniform} multiplies $R_d$ by $\log 2$.
In the strong-power coloring formulation, unsupported words can equivalently be retained as isolated vertices.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}p{.33\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Statement & Declaration\\
\midrule
Theorem~\ref{thm:uniform} & \Lean{finite\_side\_information\_deadline\_exponential\_converse}\\
Theorem~\ref{thm:rate}, fixed $d$ & \Lean{normalizedBlockChromaticEntropy\_le\_fixedLookaheadRate}\\
Theorem~\ref{thm:rate}(a) & \Lean{finite\_side\_information\_sublogarithmic\_success}\\
Theorem~\ref{thm:rate}(b) & \Lean{finite\_side\_information\_diverging\_sublogarithmic\_rate}\\
Corollary~\ref{cor:criterion} & \Lean{finiteSideInformationPairwiseSublogarithmicCriterion}\\
Proposition~\ref{prop:finite} & \Lean{finiteSideInformationBlockSuccess\_le\_score}\\
Proposition~\ref{prop:color} & \Lean{finiteChunkColorAchievability}\\
Corollary~\ref{cor:recurrent} & \Lean{finite\_side\_information\_recurrent\_lookahead\_rate}\\
Proposition~\ref{prop:pentagon} & \Lean{Examples.pentagon\_zeroLookahead\_finite\_bound} and
\Lean{Examples.pentagon\_oneLookahead\_achievable}\\
\bottomrule
\end{tabularx}
\end{center}

For Proposition~\ref{prop:finite}, the formal proof combines the two moment bounds by a weighted arithmetic--geometric mean inequality.
For the asymptotic threshold it uses Marton's identity~\cite{marton1993} in its capacity form~\cite{csiszar1981,koulgi2003}, equating~\eqref{eq:rate} to $H(X)$ minus the asymptotic packing rate on typical words.
That argument uses type covering~\cite{csiszar2011}.
The formal library also contains an independent proof of vanishing success based on conditioning on the success event~\cite{gu2009,gu2011,tyagi2018}, concentration~\cite{hoeffding1963} and list decoding bounds~\cite{ahlswede1976,sakai2020}.

The logarithmic lower bound~\eqref{eq:logscale}, the iterated limit, the triangle calculation, the matching pentagon equalities and the comparisons with prior work are deductions in the text.
The formal proofs do not certify judgments about the literature.

\paragraph{Origin of the work.}
Ryan Saklad directed this research.
Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon contributed substantially to the mathematical arguments, formalization, literature review and writing under the author's direction.

\end{document}